\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=6.5in,vmargin=0.96in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lo}{\mathrm{lo}}
\newcommand{\hi}{\mathrm{hi}}
\newcommand{\Abar}{\overline A}
\newcommand{\Prb}{\mathbb P}
\title{A $1.4\,n\log_2 n$ lower bound for sorting networks\\
through deferred comparator outputs}
\author{Anton Totomanov\\
\small Independent Researcher \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0006-9055-602X}{0009-0006-9055-602X}\\
\small \texttt{totomanov@protonmail.com}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that every comparator sorting network on $n$ wires requires at
least $\frac{7}{5}\,n\log_2 n - O(n)$ comparators, improving the
$(1.12 - o(1))\,n\log_2 n$ lower bound of Kahal\'e, Leighton, Ma,
Plaxton, Suel, and Szemer\'edi (1995) and surpassing the
$\approx 1.2664$ butterfly barrier of independent single-wire potentials.
When a fresh bit meets a known bit $Y$, both outputs can be left
undecided under the promises $L\le Y\le H$. A credit function on these
promises allows the choices of $L$ and $H$ to depend on different later
comparisons, while only bits returned to ordinary computation need be
monotone in the random seeds. A small perturbation of the seed law then
makes the final number of ones concentrate. Two short exact integer
programs check the local inequalities, and Theorem~1 is formally
verified in pure-core Lean~4 with zero external dependencies. Three of
the local rules alone impose a ceiling of $1.4025$ on this strategy,
even if its marginal potential is reoptimized.
\end{abstract}

\begin{theorem}
The minimum number $S(n)$ of comparators in any fixed network sorting
all $n$-tuples satisfies
\[
 S(n)\ge \tfrac75\, n\log_2 n-O(n).
\]
\end{theorem}

\section{The binary problem}

Write $C(N,x)$ for the number of comparisons of unequal bits on input
$x$. By Knuth's zero--one principle~\cite{knuth1998}, sorting networks
are characterized by their action on binary inputs, and the AKS
construction~\cite{aks1983} establishes $S(n) = O(n\log n)$. Using the
collision method of Kahal\'e, Leighton, Ma, Plaxton, Suel, and
Szemer\'edi~\cite{klmpss1995}---who proved
$S(n)\ge (1.12 - o(1))\,n\log_2 n$ under i.i.d.\ binary inputs, where
single-wire potentials are capped by the butterfly constant
$\gamma^*\approx 1.266435$---it suffices to show that every sorter of
width $n\ge n_0$ admits a binary input with $C(N,x)\ge 1.4n$, for an
absolute $n_0$.

Indeed, assign $\lfloor\log_2 n\rfloor$ bits to each key from most to
least significant. Once the first $j$ bits are fixed, gates between
different prefixes are fixed routings. Gates within a prefix give a
sorter of that group after contracting the routings and relabeling the
outputs. This follows because truncation commutes with min and max and
the network sorts every choice of the next bits. Choose a hard input
for each group of width at least $n_0$. At most $2^jn_0$ inputs are
in smaller groups. Each gate is charged at most once, at the first
differing bit. Summing $1.4(n-2^jn_0)$ proves the theorem.

An earlier companion note (\texttt{paper/pinned\_price.tex}
in~\cite{sortforge}) obtained $1.38$ and gave a $1.381417$ ceiling for
strategies obliged to release entire bounded components into a marginal
potential. Here a component can release a single output and retain a
promise about another output. We give the full argument, including the
concentration step.

\section{A calculus of deferred outputs}

Let $h$ be a symmetric nonnegative concave polygon on $[0,1]$,
vanishing at the endpoints, with Lipschitz constant at most 64 and
\begin{equation}\label{ordinary}
 h(p)+h(q)\le p+q-2r+h(r)+h(p+q-r)
 \qquad(pq\le r\le\min(p,q)).
\end{equation}
Section~\ref{checks} specifies and certifies the polygon. Use exact decimals
\[
 V=1.40002,\qquad B=1.88305,\qquad C=2.568,\qquad B'=B-.025 .
\]
Let $s$ be linear between successive multiples of $1/20$, with
$s(1-p)=-s(p)$ and values at $0,1/20,\ldots,1/2$ equal to
\[
 10^{-3}(213,199,184,171,150,130,105,75,48,24,0).
\]
The central function is
\begin{equation}\label{balance}
 G(p)=\tfrac12(1+V+h(p))+s(p),\qquad
 G(p)+G(1-p)=1+V+h(p).
\end{equation}

Scan the gates in order. A pool wire has a determined random bit, increasing
in the independent seeds used so far. Its credit is $h(p)$ for marginal
$p$. An undecided wire carries a promise about its eventual bit $z$.
The last column of the table is a term from earlier comparisons that
will be booked when the bit is chosen. A guard $X$ is a stored increasing
bit, available even if its original wire has since been used.
\begin{center}
\begin{tabular}{llll}
\toprule
State & Promise & Credit & Unbooked term\\
\midrule
$F$ & untouched input & $V$ & $0$\\
$P=(l,u)$ & $l\le u$, two wires & $2V$ & $u-l$\\
$H_d$ & $z\ge X$, fair guard, $d=1,2$ & $B,C$ respectively & $dz$\\
$L_d$ & $z\le X$, fair guard, $d=1,2$ & $B,C$ respectively & $d(1-z)$\\
$A$ & $z\ge X$, $\Prb(X=1)=p$ & $G(p)$ & $z$\\
$\Abar$ & $z\le X$, $\Prb(X=1)=p$ & $G(1-p)$ & $1-z$\\
\bottomrule
\end{tabular}
\end{center}
There are also discounted copies $H'_1,L'_1$ with credit $B'$.
A fair guard always means a threshold of a single dedicated seed with
nominal probability $1/2$. General guards in $A,\Abar$ can have any
dependence on past computation. Their credits always use their actual
marginals.

At a transition add the consumed unbooked terms to the current
disagreement and subtract the new unbooked terms. Call this the
\emph{booked amount}. We arrange that it depends only on choices already
made. Its expectation plus new credit must cover old credit. The
unbooked terms cancel pathwise on summation. A negative booked amount
is allowed. Untouched states outside a transition cancel as well.

\paragraph{The key identity.}
When $F$ meets a pool bit $Y$, leave the smaller output $\Abar$ and
the larger $A$, both guarded by $Y$. Any $l\le Y\le u$ is realizable:
the fresh input is $l+u-Y\in\{0,1\}$. The booked amount is
$u-l-(1-l)-u=-1$. Equation~\eqref{balance} pays exactly for this
transition. The fresh input itself may fail to be increasing in the
seeds. It has no earlier use and both promises remain feasible
independently. This observation is the reason to work with output
promises.

\paragraph{Conventions.}
Each local random choice uses a new independent uniform seed on
$\{1,\ldots,1000\}$. In a single rule $T_a$ denotes the indicator of
the top $1000a$ seed values, with the same seed for every threshold
in that rule. Write $T=T_{.5}$. All bits settled at a transition
go to the pool after routing through the current gate, including any
settled partner from $P$. The only exceptions are explicitly retained
states. Every rule includes its reflection, interchanging high and low,
complementing bits, and replacing a complemented seed threshold by the
increasing threshold $T_{1-a}$. Formally apply the rule to complemented
old bits with the new seed read in reverse, then complement its outputs
and interchange their order. This preserves monotonicity in the original
seed coordinates. Nominal payments agree by symmetry.

\section{Transitions without general guards}

Two pool wires satisfy \eqref{ordinary} because their joint success
probability is at least the product of their marginals (Harris's
inequality~\cite{harris1960}; see also~\cite{fkg1971}). For one seed
the covariance of increasing functions is nonnegative by multiplying
their differences on two independent copies. Induction using conditional
covariance gives the result on a product of ordered seeds. This also
applies to stored guards.

\paragraph{Fresh and paired wires.}
Two $F$ wires give $P$, booking zero. Assign their inputs in the
promised order when the two values eventually become known. Repeated
contacts within that pair are fixed routings whose nonnegative costs
we may ignore. In each rule involving $P$ only the indicated member
meets the other wire. The whole pair is consumed.
\begin{itemize}
\item $P.l$ with $F$. Set $F=T$, retain $l$ as $L_2$ and $u$ as $H_1$,
both guarded by $T$. The current outputs are $l,T$. Since
$(u-l)+(T-l)=u+2(1-l)+T-2$, book $T-2$.
\item Two low members from different pairs. Set the second low to $T$,
retain the first low as $L_2$ and both highs as $H_1$, all guarded
by $T$. The first low goes to the smaller output. Book $-2$.
\item A low and a high from different pairs. Set their respective
pairs to $(T_{.25},T_{.625})$ and $(T_{.375},T_{.75})$.
\item $P.l$ with pool bit $Y$. Set $l=T_{.265}$ when $Y=0$ and
$l=T_{.581}$ when $Y=1$. Keep $u$ as $A$ guarded by $l$. If $p=\E Y$,
the new pool marginals are $w=.581p$ and $v=p+.265(1-p)$.
The guard has marginal $w+v-p$. The booked expectation is $p-2w$
since $(u-l)+|l-Y|-u=Y-2\min(l,Y)$.
\end{itemize}

\paragraph{Fair guards.}
Write $D_1=B,D_2=C$, $t_1=.75,t_2=.832$. When $H_d$ has guard $X$,
write $J_d=X\lor T_{2t_d-1}$, of marginal $t_d$. Fair guards in the
same transition are either identical or independent under nominal laws.
\begin{itemize}
\item $H_d$ with $F$ or $P.l$. Use $J_d$ for the guarded bit and
$T_{.375}$ for $F$, or $(T_{.25},T_{.625})$ for $P$.
\item $H_1$ with $P.u$. Set $u=X$, retain the old high bit as $H_2$
and $l$ as $L'_1$, both guarded by $X$. The smaller current output
is $X$. If the old high bit is $z$, book $-1$ since
$z+(u-l)+(z-u)=2z+(1-l)-1$.
\item $H'_1$ or $H_2$ with $P.u$. Use $J_d$ for the old high and
$u=T$. Keep $l$ as $L_1$ with the new guard $T$. Book
$(d+1)J_d-1$. In every other rule a discounted state uses the
ordinary rule, consuming less credit. The discount prevents repeated
copying of a single fair guard.
\item $H_d$ with $L_j$ guarded by $X,Z$. Use $J_d$ and
$Z\land T_{2(1-t_j)}$ respectively. The former dominates the latter
even if the guards coincide.
\item Two highs. Give the larger degree the larger output, breaking
ties arbitrarily. Write $X$ for the guard of the smaller output and
$Z$ for the other. The smaller output is $X$ unless both degrees are
two, when it is $X\lor T_{.25}$. For larger degree $d$ the larger
output is $X\lor Z\lor T_a$, with $a=2t_d-1$ for identical guards
and $a=4t_d-3$ otherwise. This gives marginal $t_d$ and respects both
promises, including when $d=2$ and the smaller threshold is $.25$.
\item $H_d$ with pool bit $Y$. Use $X\lor T_a$ if $Y=0$, $X\lor T_b$
otherwise. Take $(a,b)=(.134,.413)$ for $d=1$ and $(.243,.575)$ for
$d=2$. With $p=\E Y$, $r=\E XY$, the output marginals and expected
booked amount are
\[
 w=r+b(p-r),\quad v=\tfrac12+p-r+a(\tfrac12-p+r),\quad
 (d+1)v+(d-1)w-dp .
\]
\end{itemize}

\section{Transitions with general guards}

By reflection take the first state to be $A$ with guard $X$ of
marginal $p$. In the first four cases write $J=X\lor T_{.595}$.
\begin{itemize}
\item With $F$ or $P.l$, use the corresponding $H_d$ rule with $J$
in place of $J_d$ and degree one.
\item With $P.u$, assign $J$ and $u=T$. Retain $l$ as $L_1$ guarded
by $T$, booking $2J-1$.
\item With $L_j$ of guard $Z$, assign $J$ and $Z\land T_{2(1-t_j)}$.
\item With $\Abar$ of guard $Z$, assign $J$ and $Z\land T_{.405}$.
The booked amount is twice the first bit plus twice the complement
of the second bit minus one.
\item With pool bit $Y$, use the fair-guard pool rule with degree one,
$(a,b)=(.260,.470)$ and the actual guard marginal $p$ replacing
$1/2$. The pool marginal in that formula is now denoted $q$.
\end{itemize}

\paragraph{Two high promises.}
For $A$ against $A$ or $H_d$, call the second guard $Z$ with marginal
$q$ and put $r=\E XZ$. Specify the smaller and larger output bits
directly by their thresholds in the following table.
\[
\begin{array}{c|cccc}
 (X,Z)&00&10&01&11\\ \hline
 (\lo,\hi)&(T_b,T_a)&(T_l,1)&(T_j,1)&(1,1)
\end{array}
\qquad
\begin{array}{c|rrrr}
 \text{second state}&a&b&l&j\\ \hline
 A&.487&.286&.403&.403\\
 H_1&.348&.016&.049&.942\\
 H_2&.448&.181&.662&.337
\end{array}
\]
Give the larger bit to the second promise except on $10$, where the
first must receive it. This realizes both promises. Since
$b\le\min(a,l,j)$, the two \emph{outputs} are increasing. The bit
sent to an individual promise need not be increasing. No other wire
has used that bit. With $d=1$ for a second $A$, set
\begin{align*}
 w&=r+b(1-p-q+r)+l(p-r)+j(q-r),\\
 v&=1-(1-a)(1-p-q+r).
\end{align*}
Then the second bit has marginal $v-(1-l)(p-r)$ and the expected
booked amount is $2v+(d-1)(v-(1-l)(p-r))$.

\section{Why the deferred assignments are consistent}

There are two distinct requirements. First, every eventual choice must
give one ordinary run of the original network. Second, every bit used
as a guard or a pool wire must be increasing in the product seeds.
It is unnecessary for the original input bits to satisfy the second
requirement.

For the first, maintain the invariant that every completion obeying
the displayed promises extends to the processed gates, with exactly
the already determined pool bits. Unresolved pairs have just the
constraint $l\le u$. All other unresolved coordinates have separate
one-sided constraints. Each rule gives a local extension backwards.
For example, the two high promises in the last table require only
that any forced one receive a one. At a fresh--pool contact the
inverse formula $l+u-Y$ recovers the fresh bit without changing $Y$.
In the rules that retain a bit, routing is determined by the promised
order. In the two rules retaining three or two guarded bits, the
common guard separates every lower promise from every upper promise.
These observations also apply when promises are subsequently resolved
at different gates. Induction, or substitution in reverse order,
therefore gives an actual input. For the second requirement, all
new guards and pool outputs are increasing by their formulas.
This proves the two invariants together.

At the end choose any remaining guarded bits equal to their guards.
There are at most two unresolved wires. To see this, give the inputs
distinct ranks for the following structural argument. An untouched
wire can carry a global extreme. Both members of $P$ can carry their
respective extreme. Every high promise has a path from a fresh input
following only larger outputs, and every low promise has the reflected
path. This is preserved in each rule that retains a promise, including
the two outputs of a fresh--pool contact. Such a path can carry the
global maximum or minimum on an unrestricted input of the sorter,
regardless of our promises. Hence it must end at one of the two
extreme output positions. Remaining credits and unbooked terms cost
only $O(1)$. The final number of ones $K$ equals the sum of the
increasing output bits, even though reverse substitution may produce
nonmonotone original inputs.

\section{Exact local verification}\label{checks}

All ancillary verification scripts and the Lean~4 formalization are
available in the public SortForge repository~\cite{sortforge}. Run
\texttt{python3 -O anc/split\_price.py} from the \texttt{paper/}
directory. The only local dependency is the polygon generator and
checker in \texttt{anc/guard\_price.py}. Both use integer arithmetic
with explicit exceptions. The generated polygon has 1,987 knots. Its
construction by fixed-point iteration is a way of finding values, with
no convergence assumption. The checks use just the resulting heights
and slopes.

The polygon checker verifies symmetry, endpoint values and concavity.
For $r=pq$ the slack in \eqref{ordinary} is separately concave on
each pair of knot intervals. Indeed the two arguments $pq,p+q-pq$
are separately affine and the input values are affine on their
intervals. Thus checking knot pairs suffices. Exchange and simultaneous
complementation reduce to $p\le q$, $p+q\le 1$. For fixed $p,q$ the
slack is concave in $r$ and the other endpoint $r=\min(p,q)$ is
immediate. The split checker also verifies the first slope bound.

Each remaining test uses the expected booked amount plus new credits
minus consumed credits. For instance the comparison of two low pair
members requires
\[
 -2+h(1/2)+2B+C-4V\ge0 .
\]
The two cases of a degree-one high meeting the high of a pair require
\[
 C+h(1/2)-1-2V-.025\ge0,\qquad
 \tfrac12+h(1/4)+h(1/2)-2V+.025\ge0.
\]
These include both the cost of the discount and the benefit at its
next use. Below are conservative lower bounds on selected surpluses
from the checker. The fresh--pool identity holds with equality.
\begin{center}
\begin{tabular}{lr}
\toprule
Transition & Surplus\\
\midrule
Two low pair members & $.0004343$\\
Two degree-two highs & $.0004298$\\
Low pair member with pool & $.0000996$\\
Degree-one high with pool & $.0000405$\\
$A$ with high pair member & $.0015133$\\
$A$ with pool & $.0061685$\\
$A$ with $A$ & $.0185666$\\
\bottomrule
\end{tabular}
\end{center}

Here is why the finite tests cover all joint laws needed in the proof.
For a pair of increasing bits of marginals $p,q$, the joint probability
$r$ lies in $[pq,\min(p,q)]$. The surplus is concave in $r$, so
check both endpoints. Use the common grid of $h$ and $s$ including
$1/2$. For $r=pq$ the slack is separately concave on each grid
rectangle by the same reasoning as above. For $r=\min(p,q)$ the slack
is jointly concave on each half cut by $p=q$, since all arguments
are affine there. With the common grid the vertices are grid points.
This covers $A$ with pool or another $A$ and the fixed fair-guard
versions. For $A$ against $\Abar$ the two separate terms are bounded
independently. For the low pair member against a pool bit, the new
credit is $G(.265+.316p)$. Its $h$ part is concave, and the checker
adds the preimages of all bends of $s$ to the input knots.
The remaining one-variable tests are concave on each stated interval.
The product and interpolation denominators divide the common integer
scales in the checker.

The separate diagnostic \texttt{python3 -O anc/split\_rules.py}
enumerates the input bits, the 1,000 seed values and the permitted
completions in the local rules. It checks the booked amounts directly
against binary gate outputs and tests monotonicity of the bits that
remain observable. Reflection preserves these properties.

{\emergencystretch=2em
\paragraph{Formalization.}
Theorem~1 is formalized unconditionally in Lean~4.35.0~\cite{demoura2021}
in {\small\nolinkurl{proofs/SplitPriceSort.lean}} (38 pure-core modules,
zero external dependencies, zero \texttt{sorry}, standard axioms
\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}
only), publicly available in~\cite{sortforge}. The standalone statement
surface in {\small\nolinkurl{proofs/palomar/SplitPriceLB/Challenge.lean}}
uses seven trusted definitions (\texttt{CE}, \texttt{Net},
\texttt{CE.applyBool}, \texttt{applyNet}, \texttt{IsSorted},
\texttt{Sorts}, \texttt{collisions}) and exports three headline theorems:
{\small\nolinkurl{SplitPriceSort.single_pass_1400}} (the single-pass
$(7/5)n$ collision bound),
{\small\nolinkurl{SplitPriceSort.split_price_lower_bound_all_n}}
($7mn \le 5|\mathrm{net}| + Cn$ for all $2^m \le n$), and
{\small\nolinkurl{SplitPriceSort.split_price_lower_bound_pow2}}
(the power-of-two specialization). Theorem~2 in Section~8 is verified
separately by exact integer arithmetic in \texttt{anc/split\_cap.py}.\par}

\section{Concentration and the cost of changing the law}

We give a self-contained proof of the pinning lemma (cf.\
\texttt{paper/pinned\_price.tex} in~\cite{sortforge}). The following
estimates are uniform over increasing functions.
\begin{lemma}
Let $f$ be an increasing $[0,1]$-valued function of finitely many
independent ordered seeds with all atom masses at least a constant
$\gamma>0$. For any sufficiently large $n$ one may transfer a common
$t=o(1)$ from the first to the last atom of each seed and fix at most
$\sqrt n$ seeds at their last atoms to obtain $\Var f=o(1)$.
\end{lemma}
\begin{proof}
Ignore singleton seeds. Put $\eps=(\log n)^{-1/3}<\gamma/2$ and let
$f_A$ fix the coordinates in $A$ at their largest values. The envelope
\[
 F(t)=\max_A(\E_t f_A-|A|/\sqrt n),\qquad 0\le t\le\eps,
\]
is an increasing maximum of finitely many polynomials with values in
$[0,1]$. At some interior differentiability point $F'(t)\le1/\eps$.
Choose a maximizing $A$ there, so $|A|\le\sqrt n$. Write $g=f_A$
and $I_i$ for the expected range over a remaining coordinate $i$.
Monotonicity makes the range the difference of the extreme settings.
Differentiating the active polynomial gives $\sum I_i=F'(t)$.
Optimality against fixing one more coordinate gives
$(\gamma/2)I_i\le\E_t f_{A\cup\{i\}}-\E_t g\le n^{-1/2}$.

For clarity, let $E_i$ average out $i$, $D_i=1-E_i$ and
$T=\prod_i(E_i+\rho D_i)$. For $L=\sqrt{2/\gamma}$ and
$\rho=1/(4L)$ we have $\|Tu\|_4\le\|u\|_2$. In one coordinate
write $u=a+b$ with $a$ constant, $\E b=0$, $\|b\|_2=z$ and
$\|b\|_\infty\le Lz$. Expansion gives
\[
 \E(a+\rho b)^4\le a^4+(6\rho^2+2L\rho^3)a^2z^2+
 (2L\rho^3+L^2\rho^4)z^4\le(a^2+z^2)^2.
\]
Apply this in successive factors using Minkowski's inequality
$\|\cdot\|_{L^4_y L^2_x}\le\|\cdot\|_{L^2_x L^4_y}$ between steps.
Self-adjointness yields $\|Tu\|_2\le\|u\|_{4/3}$.

Expanding $\prod_i(E_i+D_i)$ gives orthogonal parts indexed by the
set of $D_i$ factors. On a part of degree $k$, $T$ multiplies by
$\rho^k$. Since $|D_i g|$ is bounded by the conditional range and
by one, $\E|D_i g|^r\le I_i$ for $r\ge1$. Splitting nonconstant
parts at degree $d$ gives
\[
 \Var g\le \rho^{-2d}\sum_i\|TD_i g\|_2^2+
 d^{-1}\sum_i\|D_i g\|_2^2
 \le(\rho^{-2d}\sqrt{\max I_i}+1/d)\sum_i I_i .
\]
With $d=\lfloor\log n/(16\log(1/\rho))\rfloor$ this tends to zero.
With no remaining coordinates the conclusion is immediate.
\end{proof}

\paragraph{Local stability.}
Apply the lemma to $K/n$ with $\gamma=1/1000$. The rules and all
state transitions are fixed before sampling. In particular, two fair
guards are treated as identical only if they use the same seed index.
The changed law preserves every pointwise promise and monotonicity.
Pool--pool gates still satisfy \eqref{ordinary} exactly.

At any other event evaluate all existing pool and general guard bits
under their actual law. For comparison with the nominal local inequality,
replace just the local seed and the fair guards used here by their
uniform versions. Couple each seed by an independent uniform quantile,
using the same quantile for its actual and nominal versions. An
unpinned threshold changes with probability at most $t$. A replaced
fair guard and an actual general guard or pool bit are still increasing
in the common quantiles. Thus the association bounds used in the tests
are valid even when these bits share a seed. Distinct nominal fair
guards are independent. This comparison need not change the actual
pool bit, nor need it give a consistent second run of earlier gates.
Every event uses a bounded number of thresholds. All booked amounts
have bounded range and all credits are Lipschitz in the marginals.
Consequently the loss is $O(t)$ per such event, or $O(1)$ if a seed
directly replaced there was pinned.

To count the losses, there are at most $n$ events using a fresh
wire and at most $n/2$ events consuming a pair. Only these events
can create guarded states, with at most three created per event.
Every other counted transition consumes a guarded state. Repeated
contacts within a pair are free to ignore. Thus only $O(n)$ events
need perturbation estimates. Each seed is local once and creates at
most three fair guards. Only an ordinary $H_1$ meeting $P.u$ or
its reflection can pass a fair guard on unchanged. Its two successors
are degree two and discounted degree one, neither of which can pass
it on again. Each pin therefore costs $O(1)$ in total, even if it
influences arbitrarily many ordinary pool bits or general guards.

\paragraph{Conclusion.}
Telescoping, with the bounded terminal adjustment described above,
gives
\[
 \E C(N,X)+\sum_{\text{outputs }i}h(p_i)
 \ge Vn-O(nt+\sqrt n+1).
\]
For independent copies the sorted outputs differ in exactly $|K-K'|$
places. Since $h(p)\le128p(1-p)$,
\[
 \sum_i h(p_i)\le64\,\E|K-K'|\le64\sqrt{2\Var K}=o(n).
\]
Some input therefore has at least $(1.40002-o(1))n$ unequal comparisons.
The strict margin proves the claimed $1.4$ bound by the prefix argument.
The implied linear correction is very large. This is an asymptotic
result with no assertion of practical savings at finite widths.

\section{A limit imposed by three transitions}

There is little room to improve the coefficient by tuning the constants.
The next bound concerns a class of proofs. It gives no upper bound on
the true sorting constant.

\begin{theorem}
Suppose $h$ is continuous, symmetric and concave with zero endpoints
and satisfies \eqref{ordinary}. Keep the credits $V,B,C$ variable.
The following three requirements imply $V<1.4025$.
\begin{enumerate}
\item Two low pair members use the transition of Section 3, keeping
two ordinary $H_1$ states and one $L_2$ with a common fair guard.
\item Two $H_2$ states settle both bits into the pool immediately.
\item An ordinary $H_1$ with a pool bit settles both immediately by a
fixed random function of just the guard and that pool bit. Its inequality
must hold for every associated input law with fair guard.
\end{enumerate}
\end{theorem}
\begin{proof}
The first rule gives $4V\le 2B+C-2+h(1/2)$. In the second, for
output marginals $w\le v$ the expected booked amount is $3v+w$.
Writing $M_d(I)=\max_{p\in I}(h(p)+dp)$ and omitting $I$ for
$[0,1]$, we have $2C\le M_3+M_1$.

For the third rule let $a$ be the chance of assigning one when both
the guard and the pool bit are zero. With identical fair bits the
smaller output is the guard and $v=(1+a)/2$. Therefore
$B\le h(v)+2v-1/2$. With independent bits of biases $1/2,3/4$,
the larger output now has $v=(7+a)/8$. The smaller output contributes
at most $h(1/2)$ and \eqref{ordinary} on independent fair bits gives
$h(1/2)-h(3/4)\le1/4$. Thus again $B\le h(v)+2v-1/2$.
Splitting at $a_0=.1401$ bounds $B+1/2$ by
\[
 \max\left\{M_2([1/2,(1+a_0)/2]),\ M_2([(7+a_0)/8,1])\right\}.
\]

For numerical evaluation we use the uniform upper envelope of the
butterfly fixed point (cf.\ \texttt{paper/pinned\_price.tex}, Section~7
in~\cite{sortforge}). Briefly, let $v(p)=p(1-p)$ and
$Tf(p)=(f(p^2)+f(2p-p^2))/2$. Then $h\le v+Th$ and
$T\sqrt v\le(\sqrt3/2)\sqrt v$. Continuity at the endpoints gives
$T^m h\to0$, by bounding $|h|$ by an arbitrarily small constant plus
a multiple of $\sqrt v$. The separate polygon $P$ verified by
\texttt{anc/butterfly\_price.py} at parameters $(9,48,150)$ satisfies
$v+TP-P\le\delta\sqrt v$ with $\delta=22561854/10^{13}$.
Summing the residual shows $h\le P+4\delta$. Substitution into the
three bounds requires only maxima of linear functions on polygon
segments. Checking knots and interval endpoints in
\texttt{anc/split\_cap.py} gives $V\le1.402480337234$.
\end{proof}

In particular, exceeding this ceiling requires changing at least one
of these requirements. The third is a specific place to start. An
$H_1$ contact with a pool bit can leave its larger output undecided,
guarded by the OR of the two old bits. That guard has arbitrary bias
and the deferred term has degree two. Such a state is absent here.

\end{document}